\documentclass[11pt,reqno]{amsart}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1.05in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[expansion=false]{microtype}
\usepackage{enumitem}
\usepackage{hyperref}
\hypersetup{
  hidelinks,
  pdftitle={Semi-continuous spectral invariants, IV: Unbounded barriers and continuation},
  pdfauthor={Yuan Gao},
  pdfsubject={Symplectic geometry},
  pdfkeywords={Floer cohomology, spectral invariants, Novikov field}
}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\title[Unbounded barriers and continuation]{Semi-continuous spectral invariants, IV:\newline Unbounded barriers and continuation}
\author{Yuan Gao}
\address{School of Mathematics, Nanjing University, Nanjing, Jiangsu Province 210093, China}
\email{yuangao@nju.edu.cn} \urladdr{}
\date{December 15, 2026}

\subjclass[2020]{53D40, 53D35, 46S10}
\keywords{Relative symplectic cohomology, reduced Floer cohomology, unbounded Hamiltonians, continuation, Novikov field, singular supports}
\begin{document}
\begin{abstract}
Consider a family of parallel circles in a symplectic two-torus parametrized by a compact zero-dimensional subset of the base circle.
We compute reduced Floer cohomology in the contractible sector for every nonnegative lower semicontinuous barrier on this set, allowing the value $+\infty$.
In degree zero the classes are Novikov-valued functions on the finite locus.
They are continuous on each compact sublevel and their weighted norms tend to zero at large heights.
Degree one gives a second copy, and ordered continuation acts by restriction.
The proof uses a flat metric to reduce the Floer equations to gradient equations and a convergent series to eliminate the maxima from the completed telescope.
For an accumulating sequence of circles, continuation can have dense nonclosed image, and the isolated circles can fail to detect a nonzero class.
For parallel Lagrangian tori in higher dimensions we compute the same weighted completion on the coefficient subspace of Part III and determine when continuation has closed image there.
\end{abstract}
\maketitle
\setcounter{tocdepth}{1}
\tableofcontents
\clearpage

\section{Introduction}

Consider parallel circles in a two-torus converging to a limit circle.
At zero barrier the coefficients of a reduced degree-zero class on these circles must converge to its coefficient on the limit circle.
Now give the successive circles heights tending to infinity and keep the limit circle at height zero.
Every circle still has finite height, yet the coefficient at the limit circle can be prescribed independently.
We will compute the continuation map and exhibit a cocycle whose only nonzero coefficient is on the limit circle.

The first issue is to determine which classes the coefficients describe.
Part III embeds a space of continuous functions isometrically into reduced cohomology.
A nonclosed image on that subspace would leave open the possibility that other classes fill in the missing limits.
On the two-torus we prove that the subspace exhausts degree zero at zero barrier and compute the whole target for each new barrier.

Let $\Lambda$ be the universal Novikov field over $\mathbb Q$, with valuation $\nu$.
For a compact zero-dimensional set $P$ in a proper interval of the $p$-circle, put $K_P=P\times S^1$ in $(\mathbb T^2,A\,dp\wedge dq)$, where $A>0$.
For a nonnegative lower semicontinuous $b:P\to[0,+\infty]$, let $F_b$ equal $b(p)$ on $L_p=\{p\}\times S^1$ and $+\infty$ off $K_P$.
Write $D_b=\{b<+\infty\}$.
Define $W_b(P,\Lambda)$ to consist of functions $u:D_b\to\Lambda$ continuous on every compact sublevel $\{b\leq r\}$, with
\begin{equation}\label{eq:intro-weight}
 w_b(u)=\inf_{D_b}(\nu(u)+b)>-\infty,
 \qquad
 \lim_{r\to\infty}\inf_{\{r<b<\infty\}}(\nu(u)+b)=+\infty.
\end{equation}
Continuity of coefficient functions always refers to the Novikov topology.
An empty finite locus gives the zero space.

\begin{theorem}[Parallel circles]\label{thm:main-all}
Let $P\subset\mathbb T^1$ be nonempty, compact, zero-dimensional, and contained in a proper coordinate interval.
Use the ambient-contractible orbit sector, integral grading, and degree-zero Novikov coefficients over $\mathbb Q$.
For every nonnegative lower semicontinuous extended barrier $b$, evaluations at the finite-height fibers induce a canonical isometric isomorphism
\begin{equation}\label{eq:main-all}
 \overline{\mathrm{HF}}^{\,0}(F_b;\Lambda)\ \cong\ W_b(P,\Lambda),
 \qquad \sigma_b(x)=w_b\bigl((\lambda_{b,p}(x))_{p\in D_b}\bigr).
\end{equation}
For $b\leq c$, ordered continuation corresponds to restriction of the coefficient function from $D_b$ to $D_c$.
In particular, for $P_\infty=\{0\}\cup\{2^{-m}:m\geq2\}$ and $b=0$,
\[
 \overline{\mathrm{SH}}_{\mathbb T^2}^{\,0}(K_{P_\infty};\Lambda)
 \cong C(P_\infty,\Lambda).
\]
\end{theorem}

We construct a sequence of Hamiltonians for each barrier, including the zero barrier.
At each stage the base Hamiltonian has a minimum in each cell of a finite interval partition of $P$.
As we refine the partition, we retain the old maxima and give every maximum at stage $i$ height $3i+3$.
The construction works for a Cantor set as well as for a convergent sequence.

The slopes on the base may grow arbitrarily large.
We stretch the flat metric in the base direction and choose a sufficiently small perfect Morse perturbation along the fiber.
A Fourier estimate forces the contractible orbits to be constant and the Floer and continuation cylinders to be independent of time.
The resulting Morse continuation maps refine the minimum coordinates, while the shift on the maxima raises valuation by at least three.
A geometric series then recovers the shifted maximum coordinates of a cycle from its minimum coordinates.
Truncating the latter gives a dense family of classes, which we identify by restriction to the clopen pieces.
The two critical points of the fiber perturbation give the two copies of the weighted space in Corollary~\ref{cor:surface-all-degrees}.

The barrier analysis also applies in every dimension to the sector already constructed in Part III.
For $K_P=P\times\mathbb T_q^n\subset\mathbb T_p^n\times\mathbb T_q^n$, let $E_0$ be that coefficient sector and let $E_b$ be the closure of its image under continuation $R_b$.
We prove
\begin{equation}\label{eq:intro-sector}
 \sigma_b(R_b\iota_P(f))=\inf_P(\nu(f)+b),\qquad E_b\cong W_b(P,\Lambda).
\end{equation}
For the lower bound we approximate $b$ from below by continuous functions and use compactness of the sublevels.
For the upper bound we restrict to a fiber of finite height, undo the scalar shift there, and apply the unweighted relative closed--open map of Part III.

For nonempty $D_b$, the image $R_b(E_0)$ is closed exactly when $D_b$ is closed and $b$ is bounded there.
If $b\leq c$ are finite everywhere, the map $E_b\to E_c$ is injective with dense image.
It has closed image exactly when $\sup_P(c-b)<+\infty$, in which case this supremum is its optimal inverse filtration loss.
In the two-dimensional geometry of Theorem~\ref{thm:main-all}, these are statements about the entire reduced degree-zero continuation maps.
In higher-dimensional tori they are statements about the specified sectors.

For $P_\infty$ and the barrier $b(0)=0$, $b(2^{-m})=m$, the target is
\[
 \{(a_0,a_2,a_3,\ldots):\nu(a_m)+m\to+\infty\}.
\]
The image consists of the sequences with $a_m\to a_0$.
It is dense and nonclosed.
The class with $a_0=1$ and $a_m=0$ for every $m\geq2$ vanishes on a dense set of fibers.
We characterize the sets of fibers that detect all classes and the sets that recover their norms.

\subsection{Relation to the literature}

We use Groman's reduced Floer theory for lower semicontinuous Hamiltonians \cite{Groman}, finite descent due to Varolgunes \cite{VarolgunesMV}, and the coherent Floer models of Abouzaid, Groman, and Varolgunes \cite{AGV}.
Tonkonog and Varolgunes \cite{TV} construct the relative open theory and the unital closed--open maps.
We follow the strict approximation and scalar conventions of Part I \cite[Theorem 3.3 and Section 3.4]{PartI}.
The comparison on a single Lagrangian fiber and the embedding of continuous functions come from Part III \cite[Theorem 1.1 and Propositions 4.1--4.2]{PartIII}.

The locality results of Groman--Varolgunes \cite[Theorems 3.5, 6.3 and 6.21]{GVLocality} distinguish truncated, reduced, and full comparisons, and impose complete-embedding or torsion hypotheses.
A finite-area annular chart in a closed two-torus is not the complete embedding of a noncompact geometrically bounded model required there.
Groman's deformation results \cite[Theorems A and B, Corollary 5.7]{GromanDeformation} distinguish the leading-order comparison from the quantitative hypothesis that yields an ambient deformation model.
The boundary-depth calculation there concerns convex cotangent domains.
For our accumulating supports we work on the entire flat torus, where the Fourier estimate applies to every cylinder in the chosen sequence.

For background on weighted topologies on non-Archimedean function spaces see Katsaras \cite{Katsaras}.
After recalling the Floer conventions in Section~\ref{sec:setup}, we prove the barrier formula in Section~\ref{sec:barriers}.
Section~\ref{sec:weighted-completion} describes the completion and proves the range and detection criteria.
We compute the groups on the two-torus in Section~\ref{sec:geometry} and construct the cocycles for the sequence example in Section~\ref{sec:examples}.
Section~\ref{sec:analysis-extensions} treats multiplication of coefficient functions and limits of increasing barriers.

\subsection*{Acknowledgments and AI Declaration}
The author thanks Yuhan Sun for discussions on most of the questions considered in this paper and for explaining many of the technical aspects of spectral invariants.

ChatGPT drafted most of the text of this manuscript. The text was subsequently checked and revised under the author's direction.

\section{Conventions and the coefficient sector}\label{sec:setup}

Let $\Lambda$ be the universal Novikov field over $\mathbb Q$, with valuation $\nu$ and valuation ring $R=\Lambda_{\geq0}$.
In a series $\sum_r a_rT^r$ with $r\in\mathbb R$ and $a_r\in\mathbb Q$, only finitely many exponents below any given real bound may have $a_r\ne0$.
The valuation of a nonzero series is the least exponent with nonzero coefficient, and $\nu(0)=+\infty$.
We use the norm $e^{-\nu}$ and the integral grading, with $\Lambda$ in degree zero.
We use completeness of the field throughout.
Throughout the geometric statements,
\[
 M=\mathbb T_p^n\times\mathbb T_q^n,\qquad
 \omega=\sum_{j=1}^n A_j\,dp_j\wedge dq_j,\qquad A_j>0,
 \qquad K_P=P\times\mathbb T_q^n,
\]
where $P$ is a nonempty compact zero-dimensional subset of a proper coordinate cube.
In particular, $P$ is metrizable and has a clopen basis.
Put $L_p=\{p\}\times\mathbb T_q^n$.
We work with closed Hamiltonian orbits contractible in $M$ and with Lagrangian paths in the component of the constant paths.
We use $\omega(X_H,\cdot)=dH$ and the spectral sign of Parts I--III.

For a complete Floer complex $C$ with coefficient valuation $v$, distinguish
\[
 H^q(C)=\ker d^q/\operatorname{im}d^{q-1},\qquad
 \overline H^q(C)=\ker d^q/\overline{\operatorname{im}d^{q-1}},\qquad
 \sigma([z])=\sup_h v(z+dh).
\]
The reduced space is Banach, and $\sigma(x)=+\infty$ if and only if $x=0$ there \cite[Propositions 4.2--4.3]{PartI}.
Completeness follows by lifting a rapidly Cauchy sequence of quotient differences and summing these lifts in the closed space of cycles.
It does not require spherical completeness or closedness of the original boundary range.

For a lower semicontinuous extended Hamiltonian $F$ bounded below, choose smooth nondegenerate minorants $H_i<F$ increasing strictly to $F$ pointwise.
Write $\overline{\mathrm{HF}}^{\,*}(F;\Lambda)$ for the reduced cohomology of the completed telescope and $\sigma_F$ for its quotient valuation.
Part I \cite[Theorem 3.3]{PartI} provides contractive ordered continuation and coherent composition, on both full and reduced theories.
For a smooth time-dependent scalar $k$, its continuation marking is
\begin{equation}\label{eq:marking}
 S_k=T^{\int_0^1k(t)\,dt}\operatorname{id}_{\mathrm{raw}},
 \qquad \sigma_{F+k}(S_kx)=\sigma_F(x)+\int_0^1k(t)\,dt.
\end{equation}
This is the scalar formula of Part I, Section 3.4.
Omitting the power of $T$ changes the marking.
For bounded changes the comparison is an isomorphism with controlled filtration loss \cite[Proposition 3.6]{PartI}.
For unbounded changes we will use only the ordered map.

For a nonnegative lower semicontinuous $b:P\to[0,+\infty]$, put
\[
 F_b(p,q)=\begin{cases}b(p)&p\in P,\\+\infty&p\notin P,\end{cases}
 \qquad \mathcal H_b=\overline{\mathrm{HF}}^{\,0}(F_b;\Lambda).
\]
The compact sublevels $\{b\leq r\}\times\mathbb T_q^n$ show that $F_b$ is lower semicontinuous.
We abbreviate $\sigma_{F_b}$ to $\sigma_b$.
For $b\leq c$, write $R_{b,c}:\mathcal H_b\to\mathcal H_c$ for ordered continuation and set $R_b=R_{0,b}$.
We use the same notation for continuation in the other degrees.
Part III \cite[Theorem 1.1]{PartIII} constructs the closed isometric embedding
\begin{equation}\label{eq:unweighted-sector}
 \iota_P:C(P,\Lambda)\longrightarrow\mathcal H_0,
 \qquad \sigma_0(\iota_P(f))=\inf_P\nu(f).
\end{equation}
Continuity here uses the valuation topology.
For clopen $C\subset P$, write $e_C=\iota_P(1_C)$; this is the marked component unit given by finite integral disjoint descent.
Define
\[
 E_0=\iota_P(C(P,\Lambda)),\qquad
 E_b=\overline{R_b(E_0)}\subset\mathcal H_b.
\]
We shall determine when the first inclusion in $R_b(E_0)\subset E_b\subset\mathcal H_b$ is an equality.
On the two-torus we will also prove $E_b=\mathcal H_b$.

We need two further facts from Part III.
First, Propositions 4.1--4.2 there identify the unweighted relative open target on a single fiber isometrically with $H^*(L_p;\Lambda)$, prove closedness of the boundary space, and give the degree-zero unit coefficient.
Second, its Theorem 1.2 gives, for continuous real-valued $a\geq0$,
\begin{equation}\label{eq:bounded-input}
 \sigma_{F_a}(R_a\iota_P(f))=\inf_P(\nu(f)+a).
\end{equation}
The proof uses weighted finite disjoint descent and uniform approximation of the real-valued profile.
The neighborhood theorem of Part II \cite[Theorem 2.8]{PartII} applies at each fixed cutoff.
To pass to the whole reduced group on the two-torus we will analyze cycles in the completed complex directly.

\newpage
\section{Unbounded barriers and fiber evaluations}\label{sec:barriers}

\begin{lemma}[Continuous minorants and compact sublevels]\label{lem:minorants}
Every nonnegative lower semicontinuous extended function $b$ on compact metrizable $P$ is the increasing pointwise limit of bounded nonnegative continuous real-valued functions $b_j$.
If $a:P\to\mathbb R\cup\{+\infty\}$ is lower semicontinuous and bounded below, then
\begin{equation}\label{eq:nested-min}
 \sup_j\inf_P(a+b_j)=\inf_P(a+b).
\end{equation}
The equality includes the value $+\infty$.
\end{lemma}
\begin{proof}
Fix a metric $d$ on $P$ and set
\[
 b_j(p)=\min\left\{j,\inf_{q\in P}(b(q)+j\,d(p,q))\right\},
\]
where an infinite infimum gives the constant $j$.
These functions are finite, nonnegative, $j$-Lipschitz, increasing in $j$, and bounded above by $b$.
If $b_j(p)$ had a finite limit strictly below $b(p)$, then at large $j$ the truncation would be inactive and approximate minimizers $q_j$ would satisfy $d(p,q_j)\to0$ with $b(q_j)$ bounded above by that limit plus a vanishing error.
Lower semicontinuity contradicts this, including when $b(p)=+\infty$.

One inequality in \eqref{eq:nested-min} follows from $b_j\leq b$.
For the other, fix any real $t<\inf_P(a+b)$.
The sets
\[
 K_j(t)=\{p\in P:a(p)+b_j(p)\leq t\}
\]
are compact and nested.
Their intersection is empty, because their defining sums increase pointwise to $a+b$.
Compactness makes some $K_j(t)$ empty.
The lower semicontinuous function $a+b_j$ attains a minimum when it is finite somewhere, so its infimum then exceeds $t$; if it is everywhere infinite the conclusion is immediate.
Taking all such $t$ proves the equality, even when the right side is infinite.
\end{proof}

For $f\in C(P,\Lambda)$ the function $\nu\circ f$ meets this lemma's hypotheses.
Its sublevels are closed, since a valuation ball of the form $\{\nu>t\}$ is open.
Compactness of $f(P)$ bounds its norm and hence bounds $\nu(f)$ below.
At a nonzero value the valuation is locally constant; at a zero it tends to $+\infty$.
These facts also cover identically zero $f$ without assigning it a finite minimum valuation.

\begin{proposition}[Finite-height evaluation]\label{prop:evaluation}
For every $p\in D_b:=\{b<+\infty\}$ there is a marked coefficient map
\[
 \lambda_{b,p}:\mathcal H_b\longrightarrow\Lambda
\]
such that, for every $x\in\mathcal H_b$ and $f\in C(P,\Lambda)$,
\begin{equation}\label{eq:evaluation}
 \nu(\lambda_{b,p}(x))+b(p)\geq\sigma_b(x),\qquad
 \lambda_{b,p}(R_b\iota_P(f))=f(p).
\end{equation}
If $b\leq c$ and $p\in D_c$, then $\lambda_{c,p}R_{b,c}=\lambda_{b,p}$.
\end{proposition}
\begin{proof}
Let $G_{b,p}$ equal $b(p)$ on $L_p$ and $+\infty$ elsewhere.
We have $F_b\leq G_{b,p}$, so ordered restriction gives a contractive map $\rho_{b,p}:\mathcal H_b\to\overline{\mathrm{HF}}^{\,0}(G_{b,p};\Lambda)$.
Let $\lambda_{0,p}^{\{p\}}$ be the unweighted single-fiber coefficient of Part III, Propositions 4.1--4.2, and define
\[
 \lambda_{b,p}=\lambda_{0,p}^{\{p\}}\,S_{b(p)}^{-1}\rho_{b,p}.
\]
This is precisely the marked restriction mechanism of Part III, equation (6.4).
The first and last maps are contractive, and reversing the scalar marking lowers the valuation by $b(p)$.
This proves the first inequality on the entire reduced domain.
The passage to reduced cohomology is valid because the unweighted relative open target has closed boundaries, and all maps in the composition are bounded.

Coherent composition identifies $\rho_{b,p}R_b$ with restriction from $F_0$ to $\chi_{L_p}+b(p)$.
Scalar naturality identifies this with $S_{b(p)}$ after unweighted restriction to $L_p$.
The factors cancel, and Part III's evaluation of component units, followed by continuity, gives $f(p)$.
Applying the same naturality square with $b\leq c$ proves the final assertion, since the difference of the two finite fiber heights is an ordinary real scalar.
No evaluation at an infinite-height fiber is defined by this construction.
\end{proof}

\begin{theorem}[Exact barrier response]\label{thm:barrier}
For every nonnegative lower semicontinuous extended $b$ and every $f\in C(P,\Lambda)$,
\begin{equation}\label{eq:barrier}
 \sigma_b(R_b\iota_P(f))=w_b(f):=\inf_{p\in P}(\nu(f(p))+b(p)).
\end{equation}
Here $a+(+\infty)=+\infty$ and $\inf\varnothing=+\infty$.
\end{theorem}
\begin{proof}
Choose $b_j$ as in Lemma~\ref{lem:minorants}.
Coherent ordered composition gives $R_b=R_{b_j,b}R_{b_j}$, and contractivity with \eqref{eq:bounded-input} gives
\[
 \sigma_b(R_b\iota_P(f))\geq\sup_j\inf_P(\nu(f)+b_j)=w_b(f).
\]
The last equality is \eqref{eq:nested-min}, not an unrestricted interchange of an infimum and a limit.
For $p\in D_b$, Proposition~\ref{prop:evaluation} gives the opposite upper bound $\nu(f(p))+b(p)$.
Taking the infimum over $D_b$ proves equality when it is nonempty, including when all evaluations vanish.
If $D_b=\varnothing$, then $F_b\equiv+\infty$.
Its strict complex is contractible by Part I, Section 3.2. For a scalar ray $H+j$, the shift raises valuation by one and $-\sum_{m\geq0}s^m$ inverts $s-\operatorname{id}$.
Both sides of \eqref{eq:barrier} are then infinite.
\end{proof}

\begin{corollary}[Kernel and recovery of the marked barrier]\label{cor:kernel}
Let $Q_b=\overline{D_b}\subset P$.
Then
\begin{equation}\label{eq:kernel}
 \ker(R_b|_{E_0})=\iota_P\{f\in C(P,\Lambda):f|_{Q_b}=0\}.
\end{equation}
Thus $R_b|_{E_0}$ is injective exactly when $D_b$ is dense in $P$.
For every clopen $C\subset P$,
\begin{equation}\label{eq:recover}
 \sigma_b(R_be_C)=\inf_C b,\qquad
 b(p)=\sup_{\substack{C\ni p\\ C\text{ clopen}}}\sigma_b(R_be_C).
\end{equation}
\end{corollary}
\begin{proof}
The reduced class $R_b\iota_P(f)$ vanishes precisely when its valuation in \eqref{eq:barrier} is infinite.
Since $b(p)$ is finite on $D_b$, this means $f|_{D_b}=0$, equivalently $f|_{Q_b}=0$ by continuity.
If $Q_b\ne P$, the clopen basis supplies a nonempty clopen set disjoint from $Q_b$, so the kernel is nontrivial.
The first formula in \eqref{eq:recover} follows by substituting $1_C$, including empty $C$.
The supremum in the second is at most $b(p)$.
For every real $t<b(p)$, the open set $\{b>t\}$ contains a clopen neighborhood $C$ of $p$, and then $\inf_C b\geq t$.
Let $t\uparrow b(p)$, allowing arbitrarily large $t$ when $b(p)=+\infty$.
\end{proof}

Thus one can recover $b$ from the labeled component classes and their continued valuations.
The kernel formula applies to the restriction of $R_b$ to $E_0$.

\section{Weighted completion and continuation ranges}
\label{sec:weighted-completion}

Let $P$ be a compact zero-dimensional metrizable space, let $\Lambda$ be the complete universal Novikov field, and write $|a|=e^{-\nu(a)}$.
For a lower semicontinuous function $b:P\to[0,+\infty]$, put $D_b=\{b<+\infty\}$, $Q_b=\overline{D_b}$, and $K_r=\{b\leq r\}$ for finite $r\geq0$.
Every $K_r$ is compact.
For a function $u:D_b\to\Lambda$, set
\[
w_b(u)=\inf_{p\in D_b}(\nu(u(p))+b(p)).
\]
Here $\nu(0)=+\infty$ and the infimum of an empty set is $+\infty$.
Define $W_b$ to consist of the functions $u$ whose restriction to every $K_r$ is continuous, for which $w_b(u)>-\infty$, and for which
\begin{equation}
\lim_{r\to+\infty}\inf_{\substack{p\in D_b\\b(p)>r}}(\nu(u(p))+b(p))=+\infty.
\label{eq:weighted-tail}
\end{equation}
If $D_b$ is empty, set $W_b=0$.
The norm on $W_b$ is $\|u\|_b=e^{-w_b(u)}$, with $e^{-\infty}=0$.
The non-Archimedean triangle inequality and scalar homogeneity follow pointwise.
If $u\ne0$, some finite-height point has $u(p)\ne0$, so $w_b(u)<+\infty$; thus this is a norm.

\begin{lemma}[Extension from a closed subset]
\label{lem:nonarch-extension}
For every nonempty closed subset $Q\subset P$, there is a continuous retraction $\rho:P\to Q$.
Consequently $f\mapsto f\circ\rho$ is a linear isometric extension $C(Q,\Lambda)\to C(P,\Lambda)$ for the uniform norms.
The restriction quotient of $C(P,\Lambda)$ by the functions vanishing on $Q$ is isometrically $C(Q,\Lambda)$.
\end{lemma}

\begin{proof}
Choose finite clopen partitions $\mathcal P_n$ of $P$, beginning with $\mathcal P_0=\{P\}$, each refining its predecessor and having mesh tending to zero for a compatible metric.
Such partitions exist by compactness and the clopen basis.
For each atom $A\in\mathcal P_n$ which is disjoint from $Q$ but whose parent $A'\in\mathcal P_{n-1}$ meets $Q$, choose $q_A\in A'\cap Q$.
These first disjoint atoms form a disjoint clopen partition of $P\setminus Q$.
Define $\rho$ to be the identity on $Q$ and to have the constant value $q_A$ on each such atom $A$.
It is continuous off $Q$.
If $q\in Q$ and $B$ is its atom at level $n$, every point of $B$ maps into $B\cap Q$: a first disjoint atom containing a point of $B$ must occur after level $n$, and its parent is contained in $B$.
Since the mesh tends to zero, this proves continuity at $q$.
Surjectivity of $\rho$ proves that extension preserves the uniform norm.
Restriction cannot increase that norm, while the extension attains it, proving the quotient assertion.
For $Q=\varnothing$, the restriction quotient is zero and extension of the zero function is immediate.
\end{proof}

\begin{theorem}[Explicit weighted completion]
\label{thm:weighted-completion}
Restriction $f\mapsto f|_{D_b}$ identifies the separated completion of $C(P,\Lambda)$ for $w_b$ with $W_b$, isometrically.
Its kernel consists of the functions vanishing on $Q_b$.
In particular, $W_b$ is a Banach space.
\end{theorem}

\begin{proof}
A continuous function on compact $P$ has a uniform lower valuation bound, say $\nu(f(p))\geq m$.
It therefore belongs to $W_b$ after restriction, since its weighted tail is bounded below by $m+r$ on $\{r<b<+\infty\}$.
The asserted kernel follows from continuity and density of $D_b$ in $Q_b$.

We first prove completeness of $W_b$.
Let $(u_j)$ be a weighted Cauchy sequence.
On $K_r$, the inequality
\[
\inf_{K_r}\nu(u_j-u_k)\geq w_b(u_j-u_k)-r
\]
shows that the sequence is uniformly Cauchy.
Completeness of $\Lambda$ gives compatible uniform limits on all compact sublevels, defining a function $u:D_b\to\Lambda$ continuous on every $K_r$.
For fixed $A$, choose $j_0$ such that $w_b(u_j-u_k)\geq A$ for all $j,k\geq j_0$.
Closedness of valuation balls permits passage to the pointwise limit and gives $w_b(u_j-u)\geq A$ for $j\geq j_0$.
Taking one such $j$ gives a finite lower bound on $w_b(u)$ by the ultrametric inequality.
To check the tail condition, take $j$ with $w_b(u-u_j)\geq A$ and then take $r$ so large that the weighted tail of $u_j$ on $\{r<b<+\infty\}$ is at least $A$.
The same bound holds for the tail of $u$.
Since $A$ is arbitrary, \eqref{eq:weighted-tail} follows, and the preceding estimates prove weighted convergence to $u$.
Only ordinary completeness of $\Lambda$ was used.

We now approximate $u$ on one compact sublevel while controlling the weighted error outside it.
Fix $u\in W_b$ and a real accuracy $A$.
Choose $r$ such that
\[
\nu(u(p))+b(p)>A\qquad(r<b(p)<+\infty).
\]
If $K_r$ is empty, the zero function is an adequate approximation.
Otherwise continuity on $K_r$ supplies a finite number $m$ with $m\leq\nu(u(p))$ for all $p\in K_r$; this is also possible when $u$ vanishes there.
Choose $s>\max\{r,A-m\}$.
Continuity of $u$ on $K_s$ gives, for each $p\in K_r$, a relatively open neighborhood on which $\nu(u-u(p))>A$.
The clopen basis of $P$ supplies a clopen neighborhood $U_p$ of $p$ whose intersection with $K_s$ is contained in that neighborhood.
Choose a finite subcover $U_{p_1},\ldots,U_{p_N}$ of $K_r$, and successively subtract the earlier sets to obtain pairwise disjoint clopen sets $V_i\subset U_{p_i}$ having the same union.
Set
\[
g=\sum_{i=1}^N u(p_i)1_{V_i}\in C(P,\Lambda).
\]
On $K_s\cap\bigcup_iV_i$, one has $\nu(u-g)>A$, hence $\nu(u-g)+b>A$.
On $K_s\setminus\bigcup_iV_i$, the function $g$ is zero and the point lies outside $K_r$, so the chosen tail estimate applies.
On $D_b\setminus K_s$, the weighted valuation of $u$ exceeds $A$, and every nonzero value of $g$ has valuation at least $m$, so $\nu(g)+b>m+s>A$.
The ultrametric inequality now gives $w_b(u-g)\geq A$.
To obtain $w_b(u-g)>A$ uniformly, perform the construction at the accuracy $A+1$.
Thus locally constant functions are dense in $W_b$.
Completeness and the kernel computation identify the separated completion.
\end{proof}

\begin{remark}
Sublevel continuity and the tail condition already imply $w_b(u)>-\infty$.
Indeed, on a sufficiently high tail the weighted valuation is nonnegative, while on the remaining compact sublevel continuity gives a uniform lower bound.
Sublevel continuity alone does not suffice.
For $P=\{0\}\cup\{2^{-m}:m\geq2\}$, take $b(0)=0$ and $b(2^{-m})=m$.
The function $u(0)=0$, $u(2^{-m})=T^{-m}$ is continuous on every sublevel and has $w_b(u)=0$.
Its weighted tail stays at valuation zero, so $u\notin W_b$.
\end{remark}

\begin{corollary}[Identification of the canonical sector]
\label{cor:sector-weighted}
In the geometry of Section~\ref{sec:setup}, use the continuation and fiber evaluations of Theorem~\ref{thm:barrier} and Proposition~\ref{prop:evaluation}.
Then $R_b\iota_P(f)\mapsto f|_{D_b}$ extends to an isometric isomorphism $E_b\cong W_b$.
Under this isomorphism, every finite-height marked evaluation is ordinary evaluation.
\end{corollary}

\begin{proof}
The barrier formula identifies the target-induced seminorm of the image of $C(P,\Lambda)$ with $w_b$.
Its closure in reduced cohomology is complete and has the stated separated completion.
Point evaluation satisfies $\nu(u(p))\geq w_b(u)-b(p)$, so the evaluations extend continuously and agree on the dense coefficient image.
\end{proof}

\begin{lemma}[Open mapping without spherical completeness]
\label{lem:banach-open-mapping}
A continuous linear bijection between Banach spaces over $\Lambda$ has continuous inverse.
\end{lemma}

\begin{proof}
Let $L:X\to Y$ be the bijection, choose $\pi\in\Lambda$ with $0<\theta=|\pi|<1$, and let $B_X=\{x:\|x\|\leq1\}$.
Since $X=\bigcup_{n\geq0}\pi^{-n}B_X$, the complete metric space $Y$ is covered by the closures of $L(\pi^{-n}B_X)$.
The Baire theorem gives nonempty interior for one of these closed sets and therefore for $\overline{L(B_X)}$ after scaling.
This last set is an additive subgroup, so it contains an open ball $B_Y(0,\delta)$ about zero.
For $y$ in this ball, choose $x_0\in B_X$ with $\|y-Lx_0\|<\theta\delta$.
Scaling the inclusion in the closure, recursively choose $x_n\in\pi^nB_X$ so that the residual after the first $n+1$ choices has norm less than $\theta^{n+1}\delta$.
The series $x=\sum_{n\geq0}x_n$ converges, has norm at most one, and satisfies $Lx=y$.
Thus $B_Y(0,\delta)\subset L(B_X)$.
Scaling an arbitrary nonzero $y$ by a power of $\pi$ now gives a bound $\|L^{-1}y\|\leq C\|y\|$ for a fixed finite $C$.
This uses the Baire theorem and convergent series, not spherical completeness.
\end{proof}

\begin{theorem}[Closed unweighted image]
\label{thm:closed-unweighted-image}
Suppose $D_b\ne\varnothing$.
The image of $C(P,\Lambda)$ in $W_b$ is closed if and only if $D_b$ is closed in $P$ and $b$ is bounded on $D_b$.
For the map from the source modulo its kernel to its image, the optimal inverse filtration loss, when finite, is
\[
\sup_{Q_b}b.
\]
Consequently the same closed-image criterion holds for $R_b(E_0)$ inside $E_b$, and inside the entire target reduced Floer group.
This last assertion concerns the image of the specified source sector.
\end{theorem}

\begin{proof}
By Lemma~\ref{lem:nonarch-extension}, the source modulo its kernel is $C(Q_b,\Lambda)$ with valuation $w_0(f)=\inf_{Q_b}\nu(f)$.
The induced map into $W_b$ is injective, continuous, and has dense image.
If its image is closed, it is all of $W_b$, and Lemma~\ref{lem:banach-open-mapping} gives a finite constant $C$ such that
\begin{equation}
w_b(f)\leq w_0(f)+C\qquad(f\in C(Q_b,\Lambda)).
\label{eq:inverse-unweighted-loss}
\end{equation}
Here $w_b(f)$ is computed on $D_b$ and does not depend on an extension to $P$.
Fix $p\in Q_b$ and a real $a<b(p)$.
Lower semicontinuity and the clopen basis give a clopen neighborhood $U$ of $p$ on which $b>a$.
Since $U\cap D_b$ is nonempty, the characteristic function $1_{U\cap Q_b}$ has unweighted valuation zero and weighted valuation at least $a$.
Thus \eqref{eq:inverse-unweighted-loss} implies $C\geq a$.
Letting $a$ increase proves $C\geq b(p)$, including the obstruction when $b(p)=+\infty$.
Therefore $\sup_{Q_b}b<+\infty$ is necessary.

Conversely, if $B=\sup_{Q_b}b<+\infty$, then $Q_b\subset D_b$ and hence $D_b=Q_b$ is closed.
For all $f\in C(Q_b,\Lambda)$,
\[
w_0(f)\leq w_b(f)\leq w_0(f)+B.
\]
The two norms are equivalent, so this image is complete and therefore closed.
The preceding test of characteristic functions proves optimality of $B$.
Closedness in the entire target is equivalent to closedness in $E_b$, because $E_b$ itself is closed.
If $D_b$ is empty, the image is zero and is closed separately.
\end{proof}

\begin{theorem}[Comparison of finite barriers]
\label{thm:finite-barrier-range}
Suppose $P\ne\varnothing$ and $0\leq b\leq c<+\infty$ everywhere on $P$, with both functions lower semicontinuous.
The identity on coefficient functions defines a continuous injective map $W_b\hookrightarrow W_c$ with dense image.
Its image is closed if and only if
\[
B=\sup_{p\in P}(c(p)-b(p))<+\infty.
\]
When finite, $B$ is the optimal constant in $w_c(u)\leq w_b(u)+B$.
Under the sector identifications, this map is continuation $R_{b,c}|_{E_b}$.
\end{theorem}

\begin{proof}
Continuity on a compact $c$-sublevel follows by restriction from the corresponding $b$-sublevel, and $w_c(u)\geq w_b(u)$.
To prove the $c$-tail condition for $u\in W_b$, fix an accuracy $A$ and choose $r$ so that $\nu(u)+b>A$ on $\{r<b<+\infty\}$.
On the compact set $\{b\leq r\}$, continuity gives a lower bound $\nu(u)\geq m$.
For a sufficiently large $s$, a point with $c>s$ either satisfies $b>r$, where the first estimate applies, or satisfies $\nu(u)+c\geq m+s>A$.
This proves $u\in W_c$.
Injectivity is pointwise, and density follows from the common dense subspace of restrictions of $C(P,\Lambda)$.

If $c\leq b+B$, the same argument in reverse uses $\{b\leq r\}\subset\{c\leq r+B\}$, the bound $w_b\geq w_c-B$, and the implication $b>r\Rightarrow c>r$ to prove $W_c\subset W_b$ and the asserted inverse estimate.
In particular the image is closed.
If the image is closed, it equals $W_c$ and the open mapping lemma gives some finite inverse loss $C$.
Fix $p\in P$ and $\varepsilon>0$.
Choose a clopen neighborhood $U$ of $p$ on which $c>c(p)-\varepsilon$.
Then
\[
w_c(1_U)\geq c(p)-\varepsilon,
\qquad
w_b(1_U)\leq b(p).
\]
The inverse bound forces $C\geq c(p)-b(p)-\varepsilon$.
Taking the supremum and letting $\varepsilon$ decrease proves necessity and optimality.
No continuity of $b$ or of $c-b$ is used.
Finally, continuation agrees with coefficient restriction on the common dense subspace by coherent composition, and hence on its completion by continuity.
\end{proof}

\subsection{Detection and norm recovery}
\label{sec:analysis-applications}

\begin{theorem}[Detecting subsets]
\label{thm:detecting-subsets}
For $S\subset D_b$, the family of point evaluations on $S$ detects $W_b$ (has trivial common kernel) if and only if $S$ meets every nonempty subset $U\subset D_b$ such that $U\cap K_r$ is clopen in $K_r$ for every finite $r$.
\end{theorem}

\begin{proof}
Every such characteristic function $1_U$ belongs to $W_b$. It is continuous on every sublevel, its weighted valuation is nonnegative, and its weighted tail on $\{r<b<+\infty\}$ is at least $r$.
If $U$ is nonempty and misses $S$, this gives a nonzero element killed by all evaluations on $S$.
Conversely, for a nonzero $u\in W_b$, choose $p$ with $a=u(p)\ne0$ and a clopen ball in $\Lambda$ containing $a$ and avoiding zero, for example $\{z:|z-a|<|a|\}$.
Its inverse image $U$ is nonempty and has clopen intersection with every $K_r$ by sublevel continuity.
If $S$ meets $U$, then $u$ has a nonzero value on $S$.
\end{proof}

\begin{theorem}[Norm recovery]
\label{thm:norm-recovery}
For $S\subset D_b$, the identity
\[
w_b(u)=\inf_{p\in S}(\nu(u(p))+b(p))\qquad(u\in W_b)
\]
holds if and only if, for every clopen $C\subset P$,
\begin{equation}
\inf_{C\cap S}b=\inf_{C\cap D_b}b.
\label{eq:clopen-norm-recovery}
\end{equation}
\end{theorem}

\begin{proof}
Necessity follows by evaluating $1_C$.
For sufficiency, denote the right-hand valuation on $S$ by $w_S$.
For a locally constant function $f=\sum_i a_i1_{C_i}$ on a clopen partition, condition \eqref{eq:clopen-norm-recovery} gives
\[
w_S(f)=\min_i\bigl(\nu(a_i)+\inf_{C_i\cap S}b\bigr)=w_b(f).
\]
Always $w_S\geq w_b$.
If $u\ne0$, choose by density a locally constant $f$ with $w_b(u-f)>w_b(u)$.
Then $w_b(f)=w_b(u)$, and $w_S(u-f)>w_S(f)$.
The strong triangle inequality, applied in both directions, gives $w_S(u)=w_S(f)=w_b(u)$.
The zero function is immediate.
\end{proof}

\begin{example}[Detection without norm recovery]
On $P_\infty=\{0\}\cup\{p_m=2^{-m}:m\geq2\}$, put $b(0)=0$ and $b(p_m)=1$.
This is lower semicontinuous and bounded, so $W_b=C(P_\infty,\Lambda)$ as a set, with an equivalent norm.
The isolated points form a dense detecting set, since the functions are continuous on all of $P_\infty$.
For the constant function $1$, however, $w_b(1)=0$, while the infimum over the isolated points is $1$.
Detection therefore does not imply norm recovery.
\end{example}

\section{Reduced Floer cohomology on the two-torus}\label{sec:geometry}

Throughout this section $M=\mathbb T_p\times\mathbb T_q$, $\omega=A\,dp\wedge dq$ with $A>0$, and $P$ is a nonempty compact zero-dimensional subset of a proper base interval.
For $P=\{0\}\cup\{2^{-m}:m\ge2\}$, one can take the cells at stage $i$ to be the singletons $\{2^{-m}\}$ for $2\leq m\leq N_i$ and the tail $\{0\}\cup\{2^{-m}:m>N_i\}$, where $N_i\to\infty$.
The shrinking tail cell keeps track of the accumulation fiber at every stage.

\subsection{A global Floer--Morse calculation on the flat torus}\label{subsec:flat-calculation}

A base Hamiltonian may have arbitrarily large slopes as its wells separate.
We compensate for these slopes by changing the constant compatible metric.
This gives an exact calculation on the ambient torus, without a confinement or locality assumption.
Write $\omega=A\,dp\wedge dq$, with both coordinates of period one, and set
\[
 g_\lambda=A\begin{pmatrix}\lambda&0\\0&\lambda^{-1}\end{pmatrix},\qquad
 J_\lambda=\begin{pmatrix}0&-\lambda^{-1}\\\lambda&0\end{pmatrix}.
\]
Fix a smooth perfect Morse function $k:S^1\to[-1,0]$ with $k(q_-)=-1$ at its minimum and $k(q_+)=0$ at its maximum.
For $H(p,q)=h(p)+\delta k(q)$, $\delta>0$, the Hessian has operator norm
\begin{equation}\label{eq:anisotropic-hessian}
 \|\operatorname{Hess}_{g_\lambda}H\|_\infty
 =\max\left\{\frac{\|h''\|_\infty}{A\lambda},\frac{\delta\lambda\|k''\|_\infty}{A}\right\}.
\end{equation}
Thus a large $\lambda$ controls the base term, and a sufficiently small positive $\delta$ controls the other term.

\begin{lemma}[Fourier coercivity]\label{lem:fourier-coercivity}
Let $H_s=h_s(p)+\delta_s k(q)$, with $\delta_s,\lambda_s>0$. Assume that all data are smooth and constant in $s$ outside a compact interval.
Assume their endpoint Hamiltonians are Morse and
\begin{equation}\label{eq:fourier-smallness}
 \sup_s\left(\|\operatorname{Hess}_{g_{\lambda_s}}H_s\|_\infty+\tfrac12|\partial_s\log\lambda_s|\right)<2\pi.
\end{equation}
Every ambient-contractible one-periodic endpoint orbit is a nondegenerate constant orbit.
Every finite-energy continuation cylinder between such orbits is independent of $t$ and solves the ascending-gradient equation
\[
 \partial_su=\nabla_{g_{\lambda_s}}H_s(u).
\]
At such a cylinder, its mean-zero Fourier linearization is invertible.
Its zero Fourier linearization and orientation line are the ordinary Morse continuation ones.
The same assertions apply to autonomous differential cylinders.
\end{lemma}

\begin{proof}
A contractible periodic orbit lifts to a periodic curve $x:S^1\to\mathbb R^2$.
Its velocity $v=\partial_tx$ has mean zero and satisfies
\[
 \|\partial_tv\|_{L^2}\leq\|\operatorname{Hess}_{g_\lambda}H\|_\infty\|v\|_{L^2}.
\]
The circle Poincar\'e inequality has constant $2\pi$, so $v=0$.
At a critical point the infinitesimal generator of the linearized flow has norm less than $2\pi$, so no nonzero multiple of $2\pi\sqrt{-1}$ can be an eigenvalue.
The zero eigenvalue is excluded by the Morse condition.
This proves nondegeneracy.

With $\omega(X_H,\cdot)=dH$, the Floer equation, from input at $s=-\infty$ to output at $s=+\infty$, is
\[
 \partial_su+J_{\lambda_s}\partial_tu-\nabla_{g_{\lambda_s}}H_s(u)=0.
\]
All loops of a cylinder with contractible ends are contractible, so it lifts to a map $\mathbb R\times S^1\to\mathbb R^2$ periodic in $t$.
Set
\[
 D_s=\operatorname{diag}(\sqrt{\lambda_s},\lambda_s^{-1/2}),\quad
 K_s=D_s'D_s^{-1}=\tfrac12(\partial_s\log\lambda_s)\operatorname{diag}(1,-1),\quad
 w=D_s\partial_tu.
\]
Then $D_sJ_{\lambda_s}D_s^{-1}=J_1$, and differentiating the equation gives
\[
 (\partial_s+J_1\partial_t)w
 =\left(D_s\operatorname{Hess}_{g_{\lambda_s}}H_s(u)D_s^{-1}+K_s\right)w.
\]
The matrix on the right has operator norm at most some $\eta<2\pi$.
For each $s$, $w(s,\cdot)$ has mean zero.
Nondegenerate asymptotics give exponential decay on the ends, so integration by parts is valid; equivalently one first inserts compact cutoffs and then lets their supports exhaust the cylinder.
Skew-adjointness of $J_1$ and integration by parts in $s$ and $t$ give
\[
 \|(\partial_s+J_1\partial_t)w\|_{L^2}^2
 =\|\partial_sw\|_{L^2}^2+\|\partial_tw\|_{L^2}^2
 \geq4\pi^2\|w\|_{L^2}^2.
\]
The differential equation bounds the left side by $\eta^2\|w\|_{L^2}^2$.
Hence $w=0$ and $u$ is independent of $t$.
This argument applies on the whole torus; it imposes no condition on the image of the cylinder.

At a $t$-independent cylinder the coefficients of the linearization depend only on $s$, so the zero and mean-zero Fourier subspaces are invariant.
After conjugation by $D_s$, the mean-zero block is
\[
 L=\partial_s+J_1\partial_t+B_s,\qquad \|B_s\|\leq\eta<2\pi.
\]
On the mean-zero subspace the free operator $L_0=\partial_s+J_1\partial_t$ has an inverse from $L^2$ to $W^{1,2}$.
Indeed, at Fourier frequencies $(\xi,m)$ with $m\ne0$ its symbol has both singular values equal to $(\xi^2+4\pi^2m^2)^{1/2}$.
In particular $\|L_0^{-1}\|_{L^2\to L^2}\leq 1/(2\pi)$.
Since $\|B_sL_0^{-1}\|\leq\eta/(2\pi)<1$, the Neumann series inverts $1+B_sL_0^{-1}$ and hence gives an inverse for $L$.
The usual elliptic estimates on the cylinder with nondegenerate ends give the same regularity conclusion in the Floer Sobolev spaces.
The path obtained by replacing $B_s$ with $rB_s$, $0\leq r\leq1$, consists of invertible operators and identifies its determinant orientation with that of the free Fourier operator.
The remaining block is exactly the Morse continuation operator, with its usual determinant line.
\end{proof}

Scaling a fixed endpoint Hamiltonian toward a sufficiently small Morse function introduces no degeneracy under the same Hessian bound.
The integral Floer degree is therefore its Morse index.
There is no recapping shift on $\mathbb T^2$, since $\pi_2(\mathbb T^2)=0$.
Autonomous product Morse pairs are Morse--Smale because the stable and unstable manifolds are products of the transverse one-dimensional ones.
Lemma~\ref{lem:fourier-coercivity} consequently supplies regular Floer data for their differentials.
Their signed counts are the ordinary Morse counts.
For a $t$-independent cylinder the symplectic area is zero, so its coefficient in the energy basis is
\begin{equation}\label{eq:morse-energy-coefficient}
 \text{(signed Morse count)}\,T^{H_{\rm out}(y)-H_{\rm in}(x)}.
\end{equation}
In the capped basis $e_x=T^{H(x)}\gamma_x$, these are exactly the ordinary rational Morse coefficients.
Compactness and asymptotic convergence are the usual closed aspherical Floer results underlying the complexes in Section~\ref{sec:setup}; no sphere bubbling or virtual correction occurs for these data.

\begin{lemma}[Continuation between nested wells]\label{lem:nested-continuation}
Let $h_i<h_{i+1}$ be Morse functions on the base circle such that every maximum of $h_i$ remains a maximum of $h_{i+1}$ at the same point.
Suppose each interval between consecutive old maxima contains one old minimum and a nonempty finite collection of new minima.
Choose a nondecreasing anisotropy sequence $\lambda_i$ and positive numbers $\delta_i\downarrow0$ so that
\[
 \frac{\|h_i''\|_\infty}{A\lambda_i}<\tfrac14,
 \qquad \frac{\delta_i\lambda_{i+1}\|k''\|_\infty}{A}<\tfrac14.
\]
The monotone continuation for $H_i=h_i+\delta_i k$ can be chosen so that, in capped Morse bases, each old minimum maps to the sum of its descendant minima and each old maximum maps to the same retained maximum.
The $q$-minimum and $q$-maximum continue diagonally, with no mixing of the two total-degree-one product blocks.
These maps are regular and have the ordinary incidence signs.
\end{lemma}

\begin{proof}
First vary $\lambda_i$ to $\lambda_{i+1}$, keeping the Hamiltonian fixed, over an interval long enough that $|\partial_s\log\lambda|/2<1/4$.
Next, at the fixed metric $g_{\lambda_{i+1}}$, interpolate $h_i$ to $h_{i+1}$ and $\delta_i$ to $\delta_{i+1}$ using one nondecreasing cutoff.
The bound involving $\delta_i\lambda_{i+1}$ controls the fiber term even at the end of the metric change.
Since $k\leq0$, decreasing $\delta$ increases its contribution to the Hamiltonian.
The resulting continuation is monotone and satisfies~\eqref{eq:fourier-smallness}.
Convex interpolation keeps every old maximum stationary and nondegenerate as a spatial critical point.
Intermediate births need not be nondegenerate, since continuation requires only nondegenerate ends.

Lemma~\ref{lem:fourier-coercivity} reduces all solutions to the split gradient equation.
Put $r=-s$ to follow the negative gradient from output to input.
A trajectory starting at an output minimum at $r=-\infty$ must be constant on the autonomous negative end.
Uniqueness extends it through the transition.
It cannot cross a stationary old maximum and thus remains in its parent interval.
In the positive autonomous end it tends to the unique old minimum in that interval.
Conversely, a trajectory tending to an old maximum at the positive end must equal that maximum there, since negative gradient repels from a maximum.
Uniqueness forces it to be the same stationary maximum throughout.
These facts prove the claimed base incidence maps.
For the fixed critical points of $k$, the equal-index trajectories are likewise the constant ones.

The scalar linearized operator along each equal-index trajectory has asymptotic coefficients of the same nonzero sign.
A nonzero kernel solution decays at only one end, and the same holds for the adjoint.
For a minimum-to-maximum trajectory in the ascending equation, the operator has the form $\partial_s-a(s)$ with $a(-\infty)>0>a(+\infty)$.
Every nonzero adjoint solution then grows at both ends.
The remaining index change, from a maximum to a minimum, is impossible by the stationary-maximum argument.
Thus the scalar operators are surjective.
Taking their product and using Lemma~\ref{lem:fourier-coercivity} proves Floer regularity.
With the orientation of the base circle on the unstable lines at the maxima, the retained maxima and the descendant minima all have coefficient $+1$ in the Morse bases.

Finally, an off-diagonal entry between the two degree-one product blocks would change the factor indices oppositely.
One direction requires a $q$-input maximum to a $q$-output minimum, impossible by uniqueness from the stationary maximum in the ascending equation.
The other requires a base-input maximum to a base-output minimum, equally impossible because retained maxima are stationary.
There are therefore no index-compensating product trajectories.
Formula~\eqref{eq:morse-energy-coefficient} supplies the energy-basis weights.
\end{proof}

For a sequence of base functions, first choose the nondecreasing $\lambda_i$ and then choose $\delta_i\downarrow0$ using $\lambda_{i+1}$ at step $i$.
Each continuation uses a single finite transition.
Its nonnegative energy weights make the induced shift contractive on the completed direct sum.
The comparisons in Section~\ref{sec:setup} identify this telescope with the strict Floer complex up to filtered chain homotopy.

\newpage
\subsection{Nested wells and the completed telescope}

\begin{lemma}[Nested Morse functions on the base]\label{lem:nested-wells}
For every lower semicontinuous $b:P\to[0,\infty]$, there are finite refining interval partitions $\pi_i$ of $P$, positive numbers $\epsilon_i\to0$, and smooth Morse functions $h_i:\mathbb T_p\to\mathbb R$ with the following properties.
Each cell $C\in\pi_i$ has exactly one minimum, of value
\[
 m_i(C)=\min\{i,\inf_C b\}-\epsilon_i.
\]
There is one maximum in every intervening gap, all maxima have value $a_i=3i+3$, and every old maximum remains at the same point at every later stage. There are no other critical points. On $C$,
\[
 m_i(C)\le h_i\le m_i(C)+\epsilon_i/4.
\]
The functions strictly increase, satisfy $h_i<F_b$, and converge pointwise to $F_b$ on the base.
The cells have diameter tending to zero, and a cell at stage $i+1$ lies in the open interval between the old maxima bounding its parent cell.
\end{lemma}

\begin{proof}
Start with $h_0=-2$.
Inductively $h_{i-1}|_P<\min\{b,i-1\}$, so lower semicontinuity and compactness give
\[
 \rho_i=\min_{p\in P}\bigl(\min\{b(p),i\}-h_{i-1}(p)\bigr)>0.
\]
Take $\epsilon_0=1$ and choose $0<\epsilon_i<\min\{2^{-i},\rho_i/10,\epsilon_{i-1}/2\}$.
Cut the coordinate interval at finitely many points outside $P$.
Since $P$ contains no interval, we may choose the cuts so that each piece meeting $P$ has diameter less than $1/i$ and oscillation of $h_{i-1}$ less than $\epsilon_i$.
For $i>1$ include the old cuts and separate the pieces at the old maxima.
Shrinking the pieces slightly gives disjoint compact intervals with $P$ in the union of their interiors.
Their nonempty intersections with $P$ form the refining clopen partition $\pi_i$.
For each cell,
\[
 m_i(C)-\sup_C h_{i-1}\ge\rho_i-2\epsilon_i>8\epsilon_i.
\]
Choose disjoint slightly larger intervals $J_i(C)$, inside the parent intervals when $i>1$, on which $h_{i-1}<m_i(C)-4\epsilon_i$.
They can have diameter less than $2/i$ and contain $C$ in their interiors.

In each $J_i(C)$ choose a smaller interval $I_i(C)$ with $C$ in its interior.
Place a nondegenerate minimum of height $m_i(C)$ at $x_i(C)\in C$ and increase the function on both sides, keeping it below $m_i(C)+\epsilon_i/4$ on $I_i(C)$.
Reach height $a_i-1$ at each endpoint of $J_i(C)$.
Join consecutive intervals by an arc with values at least $a_i-1$ and one nondegenerate maximum of height $a_i$.
Keep an old maximum if there is one in the gap.
There is at most one, since every old interval between maxima contains a child cell.
In the other gaps choose any interior point.

For smoothness, prescribe quadratic germs at the extrema and derivatives of the required signs on the intervening arcs.
Start with derivatives small enough on each subinterval and add signed bump functions in its interior to attain the prescribed differences in height.
This keeps the derivatives nonzero away from the extrema.

On $J_i(C)$ the resulting function exceeds $h_{i-1}$ by more than $4\epsilon_i$.
Off these intervals it is at least $a_i-1>a_{i-1}\ge h_{i-1}$.
Its value on $C$ is less than $b$ by at least $3\epsilon_i/4$.
Off $P$, the shrinking intervals $J_i(C)$ eventually avoid every fixed point, and the function tends to infinity there.
If $C_i(p)$ is the cell containing $p$, lower semicontinuity and the shrinking cell diameter give
\[
 \lim_i\min\{i,\inf_{C_i(p)}b\}=b(p),
\]
also when the right-hand side is infinite. The two displayed bounds on $h_i|_P$ now prove pointwise convergence.
\end{proof}

With $k$ as in \eqref{eq:anisotropic-hessian}, choose $\lambda_i$ and $\delta_i$ as in Lemma~\ref{lem:nested-continuation} and set
\[
 H_i(p,q)=h_i(p)+\delta_i k(q).
\]
Since $k\leq0$ and $\delta_i\downarrow0$, these Hamiltonians increase strictly to $F_b$.
For any continuous time-dependent $G<F_b$, the increasing open sets $\{H_i>G\}$ cover the compact space $S^1\times M$.
Thus some $H_i$ dominates $G$ everywhere.
Lemmas~\ref{lem:fourier-coercivity} and \ref{lem:nested-continuation} give nondegeneracy and regularity in the contractible sector, which is preserved by the differential and continuation.
No bound on the slopes of $h_i$ is needed.

\begin{proposition}[The explicit ray]\label{prop:explicit-morse-ray}
Let $V_i$ be generated by the minima of $h_i$ and $U_i$ by its maxima. In the $q_-$ summand put
\[
 \mu_i(C)=m_i(C)-\delta_i,\qquad \alpha_i=a_i-\delta_i.
\]
In this summand the stage complex is $V_i\to U_i$ in degrees zero and one.
Write $C_-(e)$ and $C_+(e)$ for the cells on the two sides of a maximum $e$, ordered according to the incidence signs. Then
\begin{equation}\label{eq:tree-differential}
 d_i v_C=\sum_e\bigl(\mathbf 1_{C=C_+(e)}-\mathbf 1_{C=C_-(e)}\bigr)
                T^{\alpha_i-\mu_i(C)}e.
\end{equation}
When the partition has one cell, the two incidences at its unique maximum cancel.
Continuation is given by
\begin{equation}\label{eq:tree-continuation}
 v_C\longmapsto\sum_{C'\subset C}T^{\mu_{i+1}(C')-\mu_i(C)}v_{C'},\qquad
 e\longmapsto T^{\alpha_{i+1}-\alpha_i}e_{\rm retained}.
\end{equation}
The $q_+$ summand is a second copy, shifted up one degree, obtained by replacing $\mu_i,\alpha_i$ with $m_i,a_i$.
There are no differentials or continuation terms between the copies.
In both copies every edge continuation raises valuation by at least three.
\end{proposition}

\begin{proof}
The two gradient arcs at a base maximum have opposite incidence signs.
By \eqref{eq:morse-energy-coefficient} each contributes the power of $T$ given by the difference of the endpoint actions.
On the $q$-circle the two arcs have the same endpoints and opposite signs, so their contributions cancel.
We order the factors with the base first for the tensor-product signs.

Lemma~\ref{lem:nested-continuation} gives the descendant minima, the retained maxima and the absence of mixed terms.
Inserting their actions in \eqref{eq:morse-energy-coefficient} gives \eqref{eq:tree-continuation}.
Indeed $a_{i+1}-a_i=3$ and $\delta_{i+1}\leq\delta_i$.
In the action-rescaled bases one can also check the chain-map identity directly.
The two cells adjacent to a new maximum have the same parent, so their incidence contributions cancel.
\end{proof}

\begin{lemma}[Eliminating all edge coordinates]\label{lem:edge-elimination}
For the completed telescope of the first copy, let $V=\widehat{\bigoplus}_iV_i$ and $U=\widehat{\bigoplus}_iU_i$, let $s_V,s_U$ be the continuation shifts, and let $d:V\to U$ be the diagonal incidence differential.
Its degree-zero cycle space is isometrically
\begin{equation}\label{eq:cycle-graph}
 \Gamma(V),\qquad \Gamma(a)=\bigl(a,-(s_U-1)^{-1}da\bigr).
\end{equation}
Consequently
\begin{equation}\label{eq:reduced-vertex-quotient}
 \overline H^0\cong V/\overline{(s_V-1)V}
\end{equation}
isometrically. The second copy contributes no degree-zero cohomology.
\end{lemma}

\begin{proof}
The completed base telescope has terms $V$, $V\oplus U$, and $U$ in degrees $-1,0,1$, with
\[
 D_{-1}u=((s_V-1)u,-du),\qquad D_0(a,c)=da+(s_U-1)c.
\]
All maps are contractive, and $s_U$ raises valuation by at least three. Hence
\[
 L=(s_U-1)^{-1}=-\sum_{r\ge0}s_U^r
\]
converges as a bounded integral operator.
This gives \eqref{eq:cycle-graph}; its inverse is projection to $a$.
Both directions are contractive, and $v(\Gamma(a))=v(a)$.
The relation $ds_V=s_Ud$ gives
\[
 D_{-1}u=\Gamma((s_V-1)u),
\]
proving \eqref{eq:reduced-vertex-quotient}, with the closure required for reduced cohomology.
More explicitly, projection and the graph inclusion extend to a contractive chain deformation retract onto the vertex telescope: the only nonzero homotopy is $U\to V\oplus U$, $e\mapsto(0,Le)$.

Even for $a$ of finite support, the edge coordinate $-Lda$ may have infinitely many nonzero terms.
The geometric series ensures convergence in the completed direct sum.
In the $q_+$ copy a cycle in total degree zero would belong to the kernel of $s_V-1$ in base degree $-1$.
The first coordinate of such a vector vanishes, and then each successive coordinate vanishes by induction.
\end{proof}

\begin{proposition}[The norm of the vertex quotient]\label{prop:vertex-weighted-completion}
The separated quotient in \eqref{eq:reduced-vertex-quotient} is isometrically the completion of locally constant functions on $P$ for
\[
 w_b(f)=\inf_{p\in\{b<\infty\}}\bigl(\nu(f(p))+b(p)\bigr).
\]
The raw vertex $v_C$ corresponds to $T^{-\mu_i(C)}1_C$.
\end{proposition}

\begin{proof}
Map $v_C$ to $T^{-\mu_i(C)}1_C$.
Since $\mu_i(C)\le\inf_C b$, this map is contractive on every stage and extends to the completed direct sum with values in the weighted completion.
Formula \eqref{eq:tree-continuation} shows that it vanishes on the image of $s_V-1$ and hence on the closure of that image.

Conversely let $f$ be constant on $\pi_i$. Its representative in $V_i$ is $\sum_C T^{\mu_i(C)}f(C)v_C$. Move this vector to stage $j\ge i$ by the algebraic telescope relations. Its valuation is
\[
 \min_{C\in\pi_i}\left(\nu(f(C))+\min\{j,\inf_C b\}-\epsilon_j-\delta_j\right).
\]
Here $\min_{C'\subset C}\inf_{C'}b=\inf_C b$, with $C'$ ranging over the stage-$j$ children of $C$.
As $j$ tends to infinity the displayed minimum tends to $w_b(f)$, possibly infinite.
This gives the lower bound for the quotient valuation, and contractivity gives the upper bound.
Vectors of finite support are dense in $V$ and each can be moved to a single stage.
Conversely, the mesh tends to zero, so some $\pi_i$ refines any given finite clopen partition of $P$ by compactness and separation of its cells.
We therefore have an isometry on a dense subspace after quotienting by vectors of seminorm zero.
Theorem~\ref{thm:weighted-completion} identifies the completion with $W_b(P,\Lambda)$.
\end{proof}

\subsection{Identifying the component classes}

We now make the choices in Lemma~\ref{lem:nested-wells} simultaneously for an unweighted source and several targets.
The targets are $b$ and the functions $u_C$ equal to zero on a clopen set $C$ and to $+\infty$ on $P\setminus C$.
Thus $F_{u_C}$ is the support Hamiltonian of $K_C$.
Start the target for $C$ at the first stage at which $C$ is a union of cells.
There are only finitely many targets at each stage, and every clopen set occurs because the mesh tends to zero.
Discarding a finite initial segment has no effect on the telescope up to filtered chain homotopy.

Let $g_i$ denote the unweighted source function, with minima $-2\epsilon_i$ and maxima $a_i-1$.
For a target $u$ the prescribed heights on a cell $D$ and at a maximum are
\[
 m_i^u(D)=\min\{i,\inf_D u\}-\epsilon_i,\qquad a_i=3i+3.
\]
Choose $\epsilon_i$ small enough for all the strict gaps of the preceding targets and for the gap between $g_{i-1}$ and zero on $P$.
Use common intervals $J_i(D)$ and cores as in the lemma, controlling the oscillations of all the preceding functions.
In particular, on $J_i(D)$ we can require $g_{i-1}<-2\epsilon_i$ and $h_{i-1}^u<m_i^u(D)$ for each continuing target.
New targets impose no constraint on these intervals.
Construct $g_i$ by the same interpolation, keeping it at most $-2\epsilon_i+\epsilon_i/4$ on each core and at least $a_i-2$ outside the intervals.

For an explicit ordered choice of the target functions, put $d_D=m_i^u(D)+2\epsilon_i$.
Take a smooth nonincreasing cutoff $\chi$ equal to one on $(-\infty,0]$ and zero on $[a_i-2,\infty)$, with $|\chi'|\leq 2/(a_i-2)$.
On the interval bounded by the two maxima adjacent to $D$, set
\[
 h_i^u=g_i+1+(d_D-1)\chi(g_i).
\]
The formulas agree near every maximum.
The added quantity is between $d_D$ and $1$, both positive.
The derivative with respect to $g_i$ is at least $1-2i/(3i+1)>0$.
Thus the critical points agree, with the required heights, and on the cores the shift is constant.
Outside the intervals $J_i(D)$, $h_i^u\geq a_i-1>a_{i-1}$.
Together with the strict gaps inside the intervals, this proves monotonicity.
The convergence argument of Lemma~\ref{lem:nested-wells} applies to each target and to the source.

Choose common $\lambda_i,\delta_i$ as in Lemma~\ref{lem:nested-continuation}, taking the largest of the finitely many Hessian bounds at each stage.
Add the same $\delta_i k$ to every function.
At fixed $i$, monotone interpolation from the source to a target fixes the common critical points.
The scalar equations therefore give a diagonal comparison in the action-rescaled bases, with diagonal entries $+1$.
In these bases the stage comparisons commute with refinement.

We also check the homotopies between the two compositions in a continuation square.
One can first move the change of metric ahead of the comparison at stage $i$ by translating the two cutoffs past one another.
Throughout this move the Hessian bound holds for both stage-$i$ Hamiltonians at every intermediate metric, by the choice of $\delta_i\lambda_{i+1}$.
At the larger metric, interpolate convexly between the two monotone paths with the same endpoints, inserting long constant intervals at the intermediate stages to approach the broken paths.
The bound \eqref{eq:fourier-smallness} holds throughout the family.
Every old base maximum and the fiber maximum remain stationary.
By the scalar uniqueness argument in Lemma~\ref{lem:nested-continuation}, neither factor can go from a maximum to a minimum.
Thus there are no trajectories of index $-1$ for a degree-$-1$ comparison homotopy.
The induced telescope map has no homotopy term and acts by the stage comparisons on both summands.
In particular it preserves the action-rescaled vertex coordinates of the graph cycles.

For the target $u_C$, the minima outside $C$ have heights $j-\epsilon_j$ at stage $j$.
After eliminating the edges, the vertices there form a separate summand.
Its shift raises valuation by at least one in both copies, so the geometric series contracts this summand over the valuation ring.
This computes restriction to $K_C$ on the chosen unweighted source.

\begin{proposition}[Component classes and continuation]\label{prop:tree-marking}
Under the isometry of Proposition~\ref{prop:vertex-weighted-completion}, $\Gamma(v_C)$ represents $T^{-\mu_i(C)}R_be_C$.
The isometries commute with ordered continuation and with the finite-height fiber coefficient maps.
\end{proposition}

\begin{proof}
At zero barrier, the action-rescaled sum of all the minima with fiber coordinate $q_-$ is the ordinary Morse representative of the ambient unit.
The PSS identification follows by the scaling argument given in the proof of Corollary~\ref{cor:surface-all-degrees} below, which works for either fiber critical point.
For a member $C$ of a finite clopen partition, sum the normalized graph cycles over its cells at a common stage.
Under restriction to $K_C$ the complementary summands of the unit contract by the preceding calculation.
Under restriction to each other member the summands for $C$ contract.
Finite disjoint descent therefore identifies the full class of the sum for $C$ with the component unit, whose reduction is $e_C$.

The simultaneous ordered comparison just described preserves every normalized vertex value.
It therefore sends the unweighted normalized $C$-vertex class to $R_be_C$, proving the formula at barrier $b$.
For $b\leq c$, coherent composition gives $R_{b,c}R_be_C=R_ce_C$ on this finite span.
Continuity then identifies ordered continuation with coefficient restriction on the completed spaces.
Indeed $D_c\subset D_b$ and $\{c\leq r\}\subset\{b\leq r\}$, which give contractivity and sublevel continuity.
On $D_c$ outside a sufficiently large $b$-sublevel the weighted tail is already small for $b$.
On that sublevel the input valuation is bounded below, so increasing the $c$-cutoff gives the tail estimate there as well.

Finally Proposition~\ref{prop:evaluation} already identifies the finite-height coefficient of $R_be_C$ with $1_C(p)$.
Both that map and point evaluation on $W_b$ are bounded with loss at most $b(p)$.
Density of the marked finite clopen span extends their equality to every class.
\end{proof}

\begin{theorem}[All reduced degree-zero classes]\label{thm:all-class-sequence}
Let $P=\{0\}\cup\{2^{-m}:m\ge2\}$. For every lower semicontinuous $b:P\to[0,\infty]$, continuation and fiber evaluation induce an isometric identification
\[
 \overline{\mathrm{HF}}^{\,0}(F_b;\Lambda)=E_b\cong W_b(P,\Lambda).
\]
In particular
\[
 \overline{\mathrm{SH}}_{\mathbb T^2}^{\,0}(P\times S^1;\Lambda)\cong C(P,\Lambda).
\]
The same assertions hold for every nonempty compact zero-dimensional $P$ contained in a proper base interval; this proves Theorem~\ref{thm:main-all}.
\end{theorem}

\begin{proof}
By Lemma~\ref{lem:edge-elimination}, every degree-zero cycle is $\Gamma(a)$ with $a\in V$.
Take finitely supported vertex vectors $a_j$ converging to $a$.
Then $\Gamma(a_j)\to\Gamma(a)$ even though the edge coordinates of $\Gamma(a_j)$ may have infinite support.
By Proposition~\ref{prop:tree-marking} their classes are finite linear combinations of continued component units.
Thus the reduced group is $E_b$, and Proposition~\ref{prop:vertex-weighted-completion} identifies its valuation and range.
For $b=0$ the completion is $C(P,\Lambda)$.
The tail of the convergent sequence lies in a single cell at each finite stage.
For general $P$, Lemma~\ref{lem:nested-wells} gives the same argument with its refining interval partitions.
\end{proof}

At a point with $b(p)=+\infty$ the corresponding minimum actions tend to infinity.
If $b\equiv+\infty$, every finite clopen class has infinite quotient valuation and the reduced group is zero, in agreement with the contraction of the strict complex in Section~\ref{sec:barriers}.

\begin{corollary}[Approximation by component classes]\label{cor:finite-normal-form}
Fix the completed telescope constructed above.
For every degree-zero cycle $z$ and every real $A$, there are a locally constant $f:P\to\Lambda$, a cocycle $z_f$ representing the continued sum of full component units with coefficients $f$, and a degree-$(-1)$ cochain $h$ such that
\[
 v(z-z_f-dh)>A.
\]
\end{corollary}
\begin{proof}
Write $z=\Gamma(a)$ and choose a finitely supported $a'$ with $v(a-a')>A$.
Since $\Gamma$ is an isometry, $v(z-\Gamma(a'))>A$.
The finite telescope relations move the vertex coordinates of $a'$ to a single stage.
By Proposition~\ref{prop:tree-marking} the resulting reduced class is $R_b\iota_P(f)$ for a function constant on the cells of that stage.
Choose $z_f$ by continuing the corresponding full component units.
Then $\sigma_b([z]-[z_f])>A$, so the definition of the quotient valuation gives the required $h$.
The approximation truncates the vertex coordinates before applying $\Gamma$.
\end{proof}

\subsection{The other degrees in the surface model}\label{sec:surface-higher-degrees}

Let $\eta\in H^1(S^1;\mathbb Q)$ be the class evaluating to one on the positively oriented $q$-circle. Give $H^*(S^1;\Lambda)=\Lambda1\oplus\Lambda\eta$ the coefficient valuation
\[
 \nu_{S^1}(x1+y\eta)=\min\{\nu(x),\nu(y)\}.
\]
For $u,v\in W_b(P,\Lambda)$, use the corresponding valuation $\min\{w_b(u),w_b(v)\}$ on $u1+v\eta$. Since the second factor is finite dimensional, no additional tensor completion is involved.

\begin{corollary}[All reduced degrees on the surface]\label{cor:surface-all-degrees}
In the surface setting of Theorem~\ref{thm:all-class-sequence}, there is a marked isometric graded identification
\[
 \overline{\mathrm{HF}}^{\,*}(F_b;\Lambda)
 \cong W_b(P,\Lambda)\otimes_\Lambda H^*(S^1;\Lambda).
\]
Only degrees zero and one occur. The identification commutes with ordered continuation. At $b=0$ it is an isomorphism of graded algebras
\[
 \overline{\mathrm{SH}}_{\mathbb T^2}^{\,*}(K_P;\Lambda)
 \cong C(P,\Lambda)\otimes_\Lambda H^*(S^1;\Lambda).
\]
For general $b$, the assertion is one about graded Banach spaces and the specified continuation markings.
\end{corollary}

\begin{proof}
By Proposition~\ref{prop:explicit-morse-ray}, the complex splits into the $q_-$ and $q_+$ summands.
In each base telescope $s_U-1$ is invertible with contractive inverse, so base degree one vanishes.
Injectivity of $s_V-1$ eliminates base degree $-1$.
Only the separated quotient of Lemma~\ref{lem:edge-elimination} remains, in total degree zero for $q_-$ and total degree one for $q_+$.

For the $q_+$ copy, the vertex and edge actions are $m_i(C)$ and $a_i$, respectively.
The proof of Proposition~\ref{prop:vertex-weighted-completion}, now without the term $-\delta_i$, identifies its reduced vertex quotient isometrically with $W_b(P,\Lambda)$.
The two copies are an orthogonal direct sum in the coefficient valuation.
Their graph contractions and projections are contractive.
Consequently the graded quotient valuation is exactly the minimum of the two component valuations, as stated above.

Orient the maximum of the perfect Morse complex of the $q$-circle to represent $\eta$.
In the product Morse complex the sum of the base minima paired with $q_+$ represents $1\otimes\eta$, and pairing them with $q_-$ gives the unit.
To verify the PSS marking at a finite stage with Hamiltonian $H$, choose a scalar $\ell$ so that $H+\ell>0$.
For sufficiently small $\tau>0$, the usual Morse--PSS identification applies to $\tau(H+\ell)$.
Continue monotonically from $\tau(H+\ell)$ to $H+\ell$ by increasing the multiplier to one.
All critical points remain fixed, the Hessian stays within the bound of Lemma~\ref{lem:fourier-coercivity}, and continuation is diagonal with entries $+1$ in action-rescaled bases.
Naturality of PSS and the inverse scalar marking \eqref{eq:marking} now identify the sums at $H$ with the PSS images of $[dq]$ and the unit, respectively.
The constant caps have zero area, so the change to the energy basis contributes exactly $T^{H(x)}$ at $x$.

Let $\alpha_0$ be the supported image of this ambient degree-one class at zero barrier.
For a finite clopen partition and a member $C$, the normalized $q_+$ graph class restricts to the corresponding ambient $dq$ class on $K_C$ and to zero on the other members.
This is the same omitted-branch contraction used in Proposition~\ref{prop:tree-marking}, applied to the second copy.
Finite disjoint descent therefore identifies its full class with $e_C\alpha_0$.
The product appearing here is the unweighted supported product.
Its restrictions preserve the ambient marking and the clopen units.
At barrier $b$, simultaneous ordered comparison preserves the normalized $q_+$ vertex coordinates, so the marked finite degree-one class is the continuation $R_b(e_C\alpha_0)$.
These finite classes have dense span in the degree-one quotient.
Transitivity on this dense span determines continuation on the graded completion.

Finally consider the unweighted product.
On the finite clopen span, the degree-zero products are the clopen intersection products, the degree-one classes are their products with $\alpha_0$, and $\alpha_0^2=0$ because ambient restriction preserves the product and $dq\smile dq=0$.
Equivalently, the computed degree-two group vanishes.
This gives precisely the tensor-product algebra on locally constant coefficients.
The zero-loss product is continuous, so density extends this identity to $C(P,\Lambda)\otimes H^*(S^1;\Lambda)$.
No fixed-barrier product is asserted for an unbounded $b$.
\end{proof}

\section{Completed classes on a sequence of fibers}\label{sec:examples}

Put $P=P_\infty$, where
\[
 P_\infty=\{0\}\cup\{p_m=2^{-m}:m\geq2\},\qquad
 b(0)=0,\quad b(p_m)=m.
\]
The barrier is lower semicontinuous since $0\leq\liminf_m b(p_m)$ and the other points are isolated.
It is finite everywhere and unbounded.

Every sublevel $\{b\leq r\}$ with $0\leq r<+\infty$ is a finite discrete set containing $0$.
The weighted-space theorem therefore gives
\begin{equation}\label{eq:sequence-space}
 W_b=\{(a_0,a_2,a_3,\ldots):\nu(a_m)+m\longrightarrow+\infty\},
 \qquad
 w_b(a)=\min\{\nu(a_0),\inf_{m\geq2}(\nu(a_m)+m)\}.
\end{equation}
The displayed tail condition already bounds the infimum below, since only finitely many remaining coordinates must be considered.
The unweighted space is the smaller space of sequences $a_m\to a_0$ in the Novikov topology.
Its image in \eqref{eq:sequence-space} is dense and nonclosed.
In these coordinates continuation leaves all coefficients fixed.
The weight changes the topology of the completion.

Put $e_m=e_{\{p_m\}}$ and
\[
 f_N=\sum_{m=2}^N1_{\{p_m\}},\qquad x_N=R_b\iota_P(f_N).
\]
The exact barrier formula gives, for $M>N\geq2$,
\begin{equation}\label{eq:partial-sum}
 \sigma_b(x_M-x_N)=\min_{N<m\leq M}m=N+1.
\end{equation}
Consequently the sequence converges to the class with profile
\[
 u(0)=0,\qquad u(p_m)=1.
\]
This profile is discontinuous at $0$ in the unweighted Novikov topology, and hence is not in $R_b(E_0)$.
The equality $\mathcal H_0=E_0$ in Theorem~\ref{thm:main-all} rules out any other preimage of $u$.
The target equality $\mathcal H_b=E_b$ shows that the image is dense in the entire target.
Thus the reduced degree-zero continuation map has dense nonclosed image, consisting exactly of the sequences converging to their accumulation coefficient.

The classes $R_b\iota_P(1-f_N)$ converge as well.
Their limit has profile
\begin{equation}\label{eq:isolated-accumulation}
 u_*(0)=1,\qquad u_*(p_m)=0,\qquad w_b(u_*)=0.
\end{equation}
The isolated fibers detect $E_0$ but miss $u_*$ in $E_b$.
In fact every fiber is needed to detect $E_b$.
Omitting $p_m$ misses $R_be_m$, and omitting $0$ misses \eqref{eq:isolated-accumulation}.

\subsection{Sharp growth thresholds}

For $s>0$ and $\alpha>0$, define
\[
 u_\alpha(0)=0,\qquad u_\alpha(p_m)=T^{-\alpha m}.
\]
The bounded sublevels of $sb$ are again finite.
Its weighted coordinates have valuations $(s-\alpha)m$, so
\begin{equation}\label{eq:growth}
 u_\alpha\in W_{sb}\quad\Longleftrightarrow\quad s>\alpha,
 \qquad w_{sb}(u_\alpha)=2(s-\alpha)\quad(s>\alpha).
\end{equation}
For $s=\alpha$ all the weighted valuations are zero, so the tail fails to vanish.
For $0<s<\alpha$ the valuations are unbounded below.
In the unweighted space the sequence fails continuity at $0$.

\subsection{Representatives in a fixed telescope}

Fix a strict target telescope.
For a reduced class $y$ and a real $a<\sigma(y)$, choose a full lift and add a boundary to obtain a representative of valuation greater than $a$.
The quotient valuation is unchanged on passing to the reduction, even when the image of the differential is not closed.

For each $m\geq2$, choose a cycle $z_m$ representing $R_be_m$ with
\[
 v(z_m)>m-\tfrac12.
\]
Then $z=\sum_{m\geq2}z_m$ converges in the fixed telescope, lies in its integral lattice, and satisfies $dz=0$ by continuity of $d$.
Its reduced class is $u$ by \eqref{eq:partial-sum}.
For the case $s>\alpha$ in \eqref{eq:growth}, take $0<\varepsilon<s-\alpha$.
Represent $T^{-\alpha m}R_{sb}e_m$ by a cycle of valuation greater than $(s-\alpha)m-\varepsilon$.
The sum of these cycles converges in the integral lattice and represents $u_\alpha$.

For $u_*$ subtract the convergent series for $u$ from a full representative of the continued unit.
For any $\varepsilon>0$ we can choose the latter representative to have valuation greater than $-\varepsilon$.
Multiplication by $T^\varepsilon$ then gives an integral representative of $T^\varepsilon u_*$.
This argument leaves open attainment at valuation zero.
Different full lifts can differ by an element of the kernel of reduction.

\subsection{A Cantor family}

Let $P$ be a scaled ternary Cantor set in a proper base interval.
Let $0$ denote its all-zero point, and let $C_m$ be the cylinder in which the first nonzero ternary digit occurs at position $m\geq1$.
The sets $C_m$ are clopen, pairwise disjoint, and accumulate only at $0$.
Set $b|_{C_m}=m$ and $b(0)=0$.
Every sublevel of finite nonnegative height is the disjoint union of $\{0\}$ and finitely many $C_m$.
In particular $\{0\}$ is open in that sublevel, even though it is not open in $P$.
Writing $\nu_m(f)=\inf_{C_m}\nu(f)$, the same argument gives
\[
 W_b=\left\{(a_0,f_1,f_2,\ldots): a_0\in\Lambda,\ f_m\in C(C_m,\Lambda),\
 \nu_m(f_m)+m\longrightarrow+\infty\right\},
\]
with valuation $\min\{\nu(a_0),\inf_m(\nu_m(f_m)+m)\}$.
The unweighted image additionally requires $\inf_{C_m}\nu(f_m-a_0)\to+\infty$.
The profiles $a_0=0,f_m=1$ and $a_0=1,f_m=0$ give the same nonclosed-image and loss-of-detection phenomena.
These are sector computations in every geometric setting of Section~\ref{sec:setup}.
For the Cantor family of circles in a two-torus, Theorem~\ref{thm:main-all} proves that they describe the entire reduced degree-zero groups and continuation image.
The refining interval partitions apply directly to this Cantor set.

\section{Function-space products and an increasing-barrier limit}
\label{sec:analysis-extensions}

\begin{proposition}[Products across barriers]
\label{prop:cross-barrier-functions}
For nonnegative lower semicontinuous extended barriers $b,c$, pointwise multiplication on $D_b\cap D_c=D_{b+c}$ defines a continuous bilinear map
\[
W_b\times W_c\longrightarrow W_{b+c},
\qquad w_{b+c}(uv)\geq w_b(u)+w_c(v).
\]
In particular $C(P,\Lambda)$ acts continuously on $W_b$ by pointwise multiplication.
\end{proposition}

\begin{proof}
On $\{b+c\leq r\}$, both functions are restrictions of continuous functions on their respective compact sublevels of height $r$.
Pointwise valuation addition proves the stated lower bound.
Write $q_b=\nu(u)+b$ and $q_c=\nu(v)+c$ on the common finite locus.
If $b+c>r$, either $b>r/2$ or $c>r/2$.
Thus the product tail is bounded below by the minimum of
\[
\inf_{b>r/2}q_b+w_c(v)
\quad\text{and}\quad
w_b(u)+\inf_{c>r/2}q_c,
\]
both of which tend to $+\infty$ when both inputs are nonzero.
If an input is zero, the conclusion is immediate.
The norm estimate gives continuity, and taking the first barrier to be zero gives the module assertion.
\end{proof}

\begin{remark}
This proposition is a function-space statement and does not construct a pair-of-pants operation in Floer theory.
It also does not make a fixed $W_b$ an algebra.
For the sequence barrier, the function with value zero at $0$ and $T^{-3m/4}$ at $p_m$ lies in $W_b$, while its square has weighted valuations $-m/2$ and does not.
\end{remark}

\begin{theorem}[Separated limit of increasing barriers]
\label{thm:increasing-barrier-limit}
Let $Z=\{b=0\}$ and let the positive integers index the inclusions $W_{sb}\hookrightarrow W_{tb}$ for $s\leq t$.
On their algebraic direct limit, define
\[
w_\infty([u])=\sup_{t\geq s}w_{tb}(u),\qquad u\in W_{sb}.
\]
This is a well-defined extended valuation and satisfies
\begin{equation}
w_\infty([u])=\inf_{p\in Z}\nu(u(p)).
\label{eq:limit-restriction}
\end{equation}
Restriction to $Z$ induces an isometric isomorphism from the quotient by the infinite-valuation subspace onto $C(Z,\Lambda)$.
The quotient is therefore complete.
For $Z=\varnothing$, it is zero.
\end{theorem}

\begin{proof}
For positive $s,t$, the finite loci coincide with $D_b$.
The proof of Theorem~\ref{thm:finite-barrier-range} establishing the inclusion and tail control applies on this common finite locus, without requiring it to be all of $P$.
Thus the algebraic limit can be regarded as the union of these function spaces.
Cofinality of the integer tails proves independence of the chosen representative.
The strong triangle inequality and scalar rule follow by taking increasing limits of the finite-barrier inequalities.

Fix $u\in W_{sb}$.
Restriction is continuous on $Z\subset\{b\leq r\}$, and the upper bound in \eqref{eq:limit-restriction} follows by taking the infimum over $Z$.
For the reverse bound, take a real $A<\inf_Z\nu(u)$, interpreting this as any finite $A$ when the right side is $+\infty$.
The weighted tail of $u$ gives a finite $r$ for which $\nu(u)+sb>A$ on $\{r<b<+\infty\}$.
If for every integer $t\geq s$ there were a point with $\nu(u)+tb\leq A$, the compact sets
\[
F_t=\{p\in\{b\leq r\}:\nu(u(p))+tb(p)\leq A\}
\]
would be nonempty and nested.
They are closed because $u$ is continuous on $\{b\leq r\}$, the extended valuation is lower semicontinuous, and $b$ is lower semicontinuous.
Their intersection would contain a point $p$.
At such a point $u(p)\ne0$, and the inequalities for arbitrarily large $t$ force $b(p)=0$ and $\nu(u(p))\leq A$, a contradiction.
Consequently for some $t$ one has $\nu(u)+tb>A$ everywhere.
To infer an infimum bound strictly above a prescribed accuracy, run the argument with an intermediate real number strictly between that accuracy and $\inf_Z\nu(u)$.
This proves \eqref{eq:limit-restriction}.

The infinite-valuation subspace is therefore exactly the kernel of restriction to $Z$.
Every continuous function on nonempty $Z$ extends continuously to $P$ by Lemma~\ref{lem:nonarch-extension}, and its extension lies in $W_b$.
Thus restriction is onto, with its quotient valuation exactly the uniform valuation by \eqref{eq:limit-restriction}.
Completeness of $C(Z,\Lambda)$ proves the final assertions; for empty $Z$, \eqref{eq:limit-restriction} makes every class have infinite valuation.
\end{proof}

\begin{remark}
This is a separated normed direct limit.
When $b$ is a positive constant, for example, a nonzero constant function survives each inclusion but its valuation tends to $+\infty$, so it becomes zero in the separated limit.

In the geometric setting put $K_Z=Z\times\mathbb T_q^n$ and let $\chi_{K_Z}$ be zero there and $+\infty$ elsewhere.
The inequality $F_{sb}\leq\chi_{K_Z}$ induces ordered restriction to $K_Z$.
On a component class indexed by $C$, transitivity and finite disjoint descent give the class indexed by $C\cap Z$, with the empty component contributing zero.
If $Z=\varnothing$ the whole target is zero.
Otherwise density and contractivity identify the map on $E_{sb}$ with $u\mapsto u|_Z$.
This realizes the separated limit of the coefficient subspaces without interchanging a limit with the cohomology of a completed telescope.
\end{remark}

\section{Scope of the calculation}

On the two-torus the graph calculation describes both reduced degrees in the contractible sector and the graded algebra at zero barrier.
For the higher-dimensional torus families the weighted calculation applies to $E_b$.
Extending it to all classes would require control of the remaining generators and their continuation maps.

Proposition~\ref{prop:cross-barrier-functions} gives a product of functions with target $W_{b+c}$.
A Floer interpretation would require compatible pair-of-pants data and comparisons with the Hamiltonian for $b+c$.
Even pointwise multiplication need not preserve a single $W_b$ when $b$ is unbounded.

Finally, in degree zero the full group in the graph model is $V/(s_V-1)V$, while the reduced group is $V/\overline{(s_V-1)V}$.
Our calculation determines the latter.
The convergent cocycles in Section~\ref{sec:examples} give full lifts of specific classes, leaving open the closedness of the boundary space and the uniqueness of such lifts.

\end{document}